%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfkeywords={common recovery, binary matroids, subset averages, minimal infeasible families, Lipschitz decoding},pdfauthor={Chunqing Liu and Chuyu Liu},pdftitle={Unbounded Minimal Obstructions to Common Linear Recovery on Short-Circuit-Connected Binary Direction Systems}}
\input{macros}

\title{Unbounded Minimal Obstructions to Common Linear Recovery on Short-Circuit-Connected Binary Direction Systems}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every \(r\ge2\) we construct \(r\) bijective labelings of one generating set of nonzero binary vectors. For every nonempty proper subfamily, one set of coefficients recovers the value of an arbitrary real function at the origin from normalized subset averages of depth at most two; the least coefficient norm is \(5\). No such depth-two linear formula works for all \(r\) labelings. Both rank and number of directions grow only linearly with \(r\), and the circuits of sizes three and four already connect the direction set. The construction arranges that each deletion preserves a triangle of labels, whereas each pair of labels has an isolated sum in at least one labeling. For \(r\ge3\), the median of any three deletion formulas, using just twelve readings, nonetheless recovers the target without knowing the labeling, with sharp Lipschitz constant \(5\). For \(r=2\), even all labeled depth-two readings admit no decoder valid for both markings.
\end{abstract}
\noindent\textbf{Keywords:} common recovery; binary matroids; subset averages; minimal infeasible families; Lipschitz decoding.\\
\textbf{2020 Mathematics Subject Classification:} Primary 41A65; Secondary 05B35, 15A03.

\section{The question and the result}
A device averages an unknown function over one or two directions at a time. Its directions are known as a set; what may be unknown is the assignment of names to those directions. Can one recover the function at the origin without knowing which assignment was used? We show that deleting \emph{any one} of an arbitrarily long list of assignments can make a sharp linear recovery rule available, although none works for the entire list. Adding short additive relations to connect all the directions need not remove this obstruction.

Here is the precise model. Let \(G\) be a finite-dimensional vector space over \(\mathbb F_2\), let \(D\subset G\setminus\{0\}\) span \(G\), and let \(L\) be a finite label set. A \emph{marking} is a bijection \(v:L\to D\). Write \(W=L\sqcup L^2\) for the nonempty ordered words of length at most two. For \(w=(a_1,\ldots,a_j)\in W\), the corresponding coordinate of \(M_v f\in\mathbb R^W\) is
\begin{equation}\label{eq:read}
(M_vf)_w=A_w^vf
=2^{-j}\sum_{I\subseteq\{1,\ldots,j\}}
 f\!\left(\sum_{i\in I}v(a_i)\right),\qquad f:G\longrightarrow\mathbb R .
\end{equation}
The empty subset contributes \(f(0)\) to the sum; there is \emph{no empty word} among the observations.
A common linear rule for a nonempty collection \(T\) is one vector \(h\in\mathbb R^W\) such that
\begin{equation}\label{eq:common}
\langle h,M_v f\rangle=f(0)\qquad (v\in T,\ f\in\mathbb R^G).
\end{equation}
Its cost is \(\|h\|_1=\sum_{w\in W}|h_w|\). This is the operator norm for perturbations measured in the data sup norm. Depth one means that only the coordinates in \(L\) are used. A blind decoder, not required to be linear, is one function \(\Phi\) of the labeled data alone satisfying \(\Phi(M_v f)=f(0)\) for every admissible \(v,f\).

A \emph{circuit} of \(D\) is an inclusion-minimal nonempty set summing to zero. We say that \(D\) is \emph{short-circuit-connected} if the hypergraph on \(D\) with just its three- and four-element circuits as edges is connected. Thus the condition concerns the underlying directions, not a graph on the markings.

\begin{theorem}\label{thm:main}
For every \(r\ge2\) there are \(G,D,L\) as above and \(r\) distinct markings of the same \(D\) with the following properties:
\begin{enumerate}
\item \(D\) is short-circuit-connected. The rank and number of directions can be taken as
\begin{equation}\label{eq:size}
(\dim G,|D|)=
\begin{cases}(6r,(21r-1)/2),&r\ \text{odd},\\
(6r+1,21r/2+1),&r\ \text{even}.\end{cases}
\end{equation}
\item Each marking has minimum linear recovery depth two. Every nonempty proper subfamily has minimum common cost \(5\) at that depth.
\item The whole family has no common linear rule at depth two, even when repeated and reversed words are retained.
\item For \(r\ge3\) there is a blind decoder on the entire space \(\mathbb R^W\) of Lipschitz constant exactly \(5\) in the sup norm, and this constant cannot be improved even on the union of attainable data. For \(r=2\) there is no blind decoder even on that union.
\end{enumerate}
\end{theorem}

For context, each single-marking constraint in \eqref{eq:common} defines an affine subspace in coefficient space. Classical Helly theory \cite{Helly} bounds the size of a minimal infeasible family in \emph{fixed} ambient dimension. Even unrestricted affine equations have arbitrarily large minimal infeasible systems as the dimension varies: the equations \(x_i=0\) for \(1\le i<r\), together with \(\sum_{i<r}x_i=1\), provide one. Neither observation realizes such equations by relabeling a single set of directions. Theorem~\ref{thm:main} gives this realization with the restricted operators \eqref{eq:read}. It imposes connectivity using precisely the lengths that govern depth-two collisions. The linear growth in \eqref{eq:size} concerns rank and number of directions, not the number \(2^{\dim G}\) of points of the group.

The single-system depth problem for these averages is treated in \cite{LL1}. For a single prescribed marking with finite optimal depth-\(k\) coefficient norm \(\kappa_k(D)\), the minimax error \(\varepsilon\kappa_k(D)\), even allowing arbitrary recovery rules, already appears in \cite[Section~1.1]{LL1}; for \(r\ge3\) we obtain sharp blind recovery for the entire marking family even though no common linear rule exists at depth two. For two markings, \cite[Definition~2.1 and Theorem~3.1]{LL2} specifies common linear recovery and identifies two-system blind recovery with common linear recovery. The cost floor \(5\) and a depth-two equality criterion in that setting appear in \cite[Lemma~4.2 and Theorem~4.3]{LL2}. For one labeled system, the short relations control its depth-two linear laws \cite[Theorem~3.1]{LL3}; the stability-gap construction of \cite[Theorem~7.2]{LL3} compares local restrictions on the \emph{labels}. Here the deletion is instead of one \emph{marking}; every label and all its readings remain present. The problem is one of exact optimal recovery, rather than selecting an estimator for one fixed observation map under noise as in \cite{EF}. Peng and Tsakiris \cite{PT} study recovery of entire signals with an unknown linear sensing map on a subspace arrangement; our requirement is a common formula for a single scalar functional with no restriction on the input function. The number \(5\) itself is not new: what matters here is its simultaneous attainment on every proper subfamily while linear feasibility fails for the full family.

\section{Two local tests}\label{sec:tests}
First record the two features of \eqref{eq:read} that a construction must reconcile. A triangle gives a short formula; an isolated sum forces one coefficient to vanish.

\begin{lemma}[Triangle and cost]\label{lem:triangle}
Suppose that three distinct labels \(a,b,c\) satisfy \(v(a)+v(b)=v(c)\) for every marking of a nonempty family. Then the family admits the common rule
\begin{equation}\label{eq:triangle}
A_a^v+A_b^v+A_c^v-2A_{ab}^v=\operatorname{ev}_0 .
\end{equation}
Its cost \(5\) is least possible. For distinct nonzero directions depth one never suffices.
\end{lemma}
\begin{proof}
The sum of the three one-letter readings is \(3f(0)/2\) plus half the sum of \(f\) at the three nonzero points of the triangle. Twice the two-letter reading is \(f(0)/2\) plus the same half-sum. For the lower bound, use the extremizer of \cite[Lemma~4.2]{LL2}:
\begin{equation}\label{eq:extreme}
f_\star(0)=5,\qquad f_\star(x)=-3\quad (x\ne0).
\end{equation}
Every one-letter reading is \(1\), as is a repeated-letter reading. Two distinct directions are independent over \(\mathbb F_2\), so the corresponding reading is \((5-3-3-3)/4=-1\). Any exact linear functional must therefore have norm at least \(5\). Finally, in a putative one-letter rule the coefficient at \(f(v(a))\) is half the coefficient of \(A_a^v\) and must vanish, separately for every \(a\). Such a rule cannot recover \(f(0)\).
\end{proof}

For each \(v\), one has \(A^v_{aa}=A^v_a\) and \(A^v_{ab}=A^v_{ba}\). Collect their common coefficients as \(c_a\) on single letters and \(b_{\{a,b\}}\) on unordered distinct pairs. Collection cannot increase the cost and does not depend on \(v\). Conversely, a collected expression is an allowed original expression by choosing one ordering for each pair.

\begin{lemma}[Isolated-sum test]\label{lem:isolate}
If for every unordered pair \(\{a,b\}\subset L\) there is a marking \(v\) for which \(x=v(a)+v(b)\notin D\) has exactly one expression as a sum of two distinct directions, no common linear rule exists.
\end{lemma}
\begin{proof}
For this \(v\), \(x\ne0\) and the coefficient of \(f(x)\) in a collected common rule is \(b_{\{a,b\}}/4\). Evaluating on the indicator of \(\{x\}\) forces it to be zero. The marking may depend on the pair, but the coefficient being eliminated does not. After every pair coefficient vanishes, only a depth-one expression remains, contrary to Lemma~\ref{lem:triangle}.
\end{proof}

\section{A connected set of directions}\label{sec:construction}
Let \(i=0,\ldots,r-1\), \(j\in\mathbb Z/3\mathbb Z\), and start with the direct sum of binary planes \(V_{ij}\) with bases \(e_{ij},f_{ij}\). Include the three nonzero directions of each plane and distinguish the first:
\begin{equation}\label{eq:d}
d_{ij,0}=e_{ij},\qquad d_{ij,1}=f_{ij},\qquad
d_{ij,2}=e_{ij}+f_{ij}.
\end{equation}
Call \(d_{ij,0}\) the \emph{representative} of its block. For even \(r\), adjoin one more direct summand \(\mathbb F_2g\); \(g\) is its sole direction and representative. Let \(N=3r+\mathbf 1_{2\mid r}\) be the resulting odd number of representatives. Set \(c_0=e_{00}\). Pair the other representatives arbitrarily into disjoint pairs \(\{a_p,b_p\}\); call their blocks leaves. Include the connector
\begin{equation}\label{eq:star}
w_p=c_0+a_p+b_p
\end{equation}
for every pair. This completes \(G,D\). The distinct supports of the \(w_p\) show that they are distinct, nonzero, and not old directions. The old directions span \(G\). Counting them and the connectors gives
\begin{equation}\label{eq:count}
|D|=9r+\mathbf 1_{2\mid r}+(N-1)/2,\qquad
\dim G=6r+\mathbf 1_{2\mid r},
\end{equation}
which is \eqref{eq:size}.

\begin{lemma}[Complete list of short circuits]\label{lem:short}
The three-circuits are precisely the nonzero triples of the planes \(V_{ij}\), and the four-circuits are precisely the sets \(Q_p=\{c_0,a_p,b_p,w_p\}\). Together they connect \(D\).
\end{lemma}
\begin{proof}
The four listed elements sum to zero, and three of them belong to distinct direct summands and are independent, so \(Q_p\) is minimal. The same is immediate for the nonzero triples. Consider any zero sum of at most four distinct directions. If it contains \(k\ge2\) connectors, those connectors have nonzero components in \(2k\) distinct leaf blocks. At most \(4-k<2k\) old directions remain; each can cancel in at most one block. With exactly one connector, the three distinct blocks in \eqref{eq:star} require three old directions, necessarily \(c_0,a_p,b_p\). Without a connector the sum vanishes block by block; the only possibility within four entries is a full plane triple. Finally, all \(Q_p\) share the center. Each representative belongs to one of these sets and every other plane direction lies in a triple with its representative. This connects all directions, including \(g\) when present.
\end{proof}

For any two distinct directions, their sum lies in \(D\) exactly when the two belong to a three-circuit. Their sum equals that of a different unordered pair exactly when the two belong to a four-circuit: different equal-sum pairs cannot overlap, and no proper subset of their four distinct nonzero elements can have zero sum. Thus a pair contained in neither of the listed kinds of circuits meets the hypothesis on \(x\) in Lemma~\ref{lem:isolate}. This is the elementary coefficient-level use of the short-relation principle in \cite[Theorem~3.1]{LL3}.

\section{Markings and the obstruction}\label{sec:marks}
Give the \(9r\) old plane directions common labels \((i,j,k)\), where \(j,k\in\mathbb Z/3\mathbb Z\). Give each connector its own label and give \(g\) a label if present. In marking \(v_t\), \(0\le t<r\), put
\begin{equation}\label{eq:mark}
v_t(i,j,k)=
\begin{cases}
d_{ij,k-j-1},&i\ne t,\\
d_{ik,j-k-1},&i=t .
\end{cases}
\end{equation}
All last subscripts are computed modulo three. In the ordinary marking of group \(i\), a row runs through a plane; in its exceptional marking, a column does. Either prescription is a bijection, and two different exceptional groups give different markings. For a given label, the ordinary and exceptional prescriptions cannot \emph{both} give a representative: that would require \(k-j=j-k=1\) modulo three. Both prescriptions are available because \(r\ge2\).

Keep all connector labels fixed if \(r\) is odd. If \(r\) is even, keep \(g\) fixed. Exactly one physical connector, say \(w_*\), uses the \(g\)-block. Choose another, \(w'\), and in \(v_0\) only interchange their labels, leaving all other connector assignments fixed. There are at least three connectors in this case. Consequently for \emph{each} connector label there is a marking sending it to a connector that does not involve \(g\).

\begin{proposition}\label{prop:obstruction}
The markings \eqref{eq:mark}, with the indicated connector assignments, satisfy the isolated-sum test.
\end{proposition}
\begin{proof}
We exhibit for each pair a marking in which the pair belongs to no triangle or four-circuit from Lemma~\ref{lem:short}.

\emph{Two old labels.} Plane labels from different groups always occupy distinct blocks. Choose a regime in which the first is not a representative. The same argument works for \(g\) and a plane label, using the latter. In either case the pair cannot lie in one plane triple, and the nonrepresentative is in no \(Q_p\).
For two labels of one group that share a row, choose its exceptional marking. Their distinct columns are then distinct blocks, and at most one label is a representative since \(j-k=1\) fixes \(k\). If they share a column, use an ordinary marking: \(k-j=1\) fixes \(j\). If both row and column differ, their blocks are distinct in either regime; choose one where the first is a nonrepresentative. There are no two distinct \(g\)-labels.

\emph{One connector and one old label.} For a plane label choose a regime in which it is a nonrepresentative: it belongs to no four-circuit, and no triangle contains a connector. For \(g\), choose a marking assigning the given connector label to one whose leaves do not include the \(g\)-block. In this case the exchange in \(v_0\) is essential to the argument.

\emph{Two connectors.} In every marking they are distinct. Every short circuit contains at most one connector, so any marking suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, parts 1--3]
Equations \eqref{eq:star}--\eqref{eq:count} and Lemma~\ref{lem:short} prove part 1. For any omitted marking \(v_t\), fix row \(j=0\) of group \(t\). In every remaining marking its three labels \(a_t=(t,0,0), b_t=(t,0,1), c_t=(t,0,2)\) occupy one full plane. Lemma~\ref{lem:triangle} gives the same cost-five formula on the whole deletion, and hence on any nonempty subfamily contained therein. This proves part 2. Applying Lemma~\ref{lem:isolate} to Proposition~\ref{prop:obstruction} proves part 3.
\end{proof}

\section{Blind recovery with sharp stability}\label{sec:blind}
The distinction between two and three or more markings is visible without reconstructing \(f\) or identifying its marking. Fix any three-element set \(J\subseteq\{0,\ldots,r-1\}\) for \(r\ge3\). For an arbitrary data vector \(y\in\mathbb R^W\), form
\begin{equation}\label{eq:median}
H_t(y)=y_{a_t}+y_{b_t}+y_{c_t}-2y_{a_tb_t},
\qquad \Phi(y)=\operatorname{med}_{t\in J}H_t(y).
\end{equation}
Here \(\operatorname{med}\) denotes the middle of three real numbers. The three label grids are disjoint, so only twelve labeled readings are needed, independently of \(r\).

\begin{proof}[Proof of Theorem~\ref{thm:main}, part 4]
If \(y=M_{v_s}f\), then \(H_t(y)=f(0)\) whenever \(t\ne s\). At least two of the three chosen values therefore agree with the target, so \(\Phi(y)=f(0)\). Each \(H_t\) has norm \(5\). If two vectors of real numbers differ coordinatewise by at most \(\eta\), each order statistic differs by at most \(\eta\), by applying the coordinatewise upper and lower bounds before sorting. Hence
\begin{equation}\label{eq:lip}
|\Phi(y)-\Phi(y')|\le5\|y-y'\|_\infty
\qquad(y,y'\in\mathbb R^W).
\end{equation}
Compare the attainable data from \(f=0\) and \eqref{eq:extreme} at any one marking: their distance is \(1\), but their targets differ by \(5\). This proves sharpness for every exact decoder. Pairwise agreement on the data ranges would also permit a norm-preserving scalar Lipschitz extension by McShane's theorem \cite{McShane}, once the pairwise cost bound is known. Formula \eqref{eq:median} supplies a decoder directly.

If \(r=2\), write \(S_i=\operatorname{im}M_{v_i}\). Single-system recovery induces a linear functional \(\tau_i\) on \(S_i\). A common decoder would force \(\tau_0=\tau_1\) on \(S_0\cap S_1\). Then \(u+v\mapsto\tau_0(u)+\tau_1(v)\), \(u\in S_0,\ v\in S_1\), is well defined on \(S_0+S_1\) and extends linearly to \(\mathbb R^W\). This contradicts part 3. This last argument is also the two-system principle of \cite[Theorem~3.1]{LL2}.
\end{proof}

\begin{corollary}[Bounded observation error]\label{cor:noise}
For \(r\ge3\), if an unknown attainable observation vector is corrupted by additive noise of sup norm at most \(\varepsilon\), the minimax absolute error in blind recovery of \(f(0)\) is \(5\varepsilon\).
\end{corollary}
\begin{proof}
The median rule gives the upper bound by \eqref{eq:lip}. In any fixed marking the two inputs \(\pm\varepsilon f_\star\) from \eqref{eq:extreme} can both produce the zero observed vector: cancel the true data with noise of norm \(\varepsilon\) when \(\varepsilon>0\). Their targets are \(\pm5\varepsilon\), so every estimator incurs error at least \(5\varepsilon\) on one. The case \(\varepsilon=0\) is immediate.
\end{proof}

\section{Size and connectivity}\label{sec:scope}
The simplest even case has six planes and the extra singleton, hence rank \(13\) and \(22\) directions. The first case with a blind decoder has nine planes, rank \(18\), and \(31\) directions. There are nine triangular and four quadrilateral circuits in the latter example; each pair of markings shares a triangular rule, but all three together require a nonlinear rule.

The short circuits rule out a nontrivial direct-sum decomposition of the direction matroid: any partition must split a short circuit, whose two nonempty parts have equal nonzero sums. They do not imply three-connectivity. In any plane place its two nonrepresentatives on one side of a partition and every other direction on the other. The first side spans the plane. All vectors on the second have component in that plane on its representative line, and the representative itself is on the second side. The two spans therefore intersect in dimension one, giving a two-separation. It remains natural to ask whether an obstruction of every size can be realized in a three-connected direction matroid, or with substantially fewer directions. The argument concerns depth two and does not rule out rules using longer words.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\medskip\noindent When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\input{references.bbl}
\end{document}

%% file: macros.tex
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}